\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{balance}
\hypersetup{pdftitle={Global inverse geometry from local static thermal response},pdfauthor={Mark Gladden},pdfsubject={C130 scalar thermal inverse geometry}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\divg}{div}

\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\cE}{\mathcal E}
\title{Global inverse geometry from local static thermal response}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We prove an exact uniqueness result for a real scalar Schr\"odinger operator on a connected closed smooth manifold of dimension at least two. The observations are its normalized equilibrium density and complete isothermal static linear response on a connected open laboratory, at one initially unknown inverse temperature. The laboratory metric is also unknown. These data determine the inverse temperature, the global metric up to an isometry extending the laboratory identification, and the potential up to an additive constant. The response is needed only modulo a smooth kernel near the laboratory diagonal. Its leading two Fourier orders recover the local metric and second thermal jet; differential virial balance then calibrates the local potential. A constrained polynomial endpoint identity recovers every transverse thermal jet, including the logarithmic information in even dimensions. Analytic continuation in heat time, elliptic unique continuation, and an established marked wave inverse theorem complete the argument. The global theorem uses arbitrary test shapes and unlimited spatial resolution. Separately, for calibrated local geometry and a controlled response remainder, we prove finite-frequency error bounds for averaged second thermal tensors, including filter gain, noise, and density errors. A closed flat torus admits an explicit remainder envelope. In an enlarged kernel class, unrestricted smooth nuisances preclude uniform stability in the chosen band-data norm. The global theorem is analytic; accompanying Lean checks cover finite algebra, calculus, and quantitative estimator components.
\end{abstract}
\vspace{0.9em}]

\section{Introduction}\label{sec:intro}
We study a scalar particle on a connected closed smooth Riemannian manifold with Hamiltonian $H=-\Delta_g+Q$. On a connected open laboratory, we observe the normalized equilibrium density and its first derivative under arbitrary scalar potential perturbations. The temperature, metric, and potential are initially unknown. We show that the density and complete static response determine the inverse temperature, global metric, and potential, up to a marked isometry and an additive energy constant.

The response is first order in perturbation amplitude, but the perturbation and detector may be any compactly supported smooth functions in the laboratory. The data are continuous linear and bilinear forms, with no restriction on their spatial resolution. This distinction is central: the proof successively extracts all high-frequency orders of a distribution kernel, and then uses analytic continuation. It is a uniqueness argument, not a practical reconstruction algorithm.

A separate quantitative result concerns a smaller target. Once the local geometry is calibrated, a density-subtracted response frequency, or a pair of frequencies when the density is uncertain, estimates an averaged second thermal tensor. We state the required remainder and measurement bounds explicitly and derive a conservative closed-torus instance. This does not extend the global uniqueness theorem to finite-resolution or noisy data.

As summarized in its publisher abstract, Mermin's finite-temperature density-functional theorem~\cite{Mermin1965} establishes potential uniqueness from the full equilibrium density at fixed temperature and chemical potential in a fixed grand-canonical setting. Here the kinetic geometry and temperature are unknown, and the observations are restricted to an open subset. Giesbertz~\cite[Sec.~5]{Giesbertz2016} distinguishes static ensemble response, which changes the equilibrium weights, from retarded response. We use the former throughout. Hunt's density--susceptibility energy functional~\cite{Hunt2002} is another relevant predecessor: the publisher-deposited abstract describes susceptibility integrated over imaginary frequencies together with nuclear positions and charges. Its full text was unavailable; the abstract alone does not establish a theorem-level distinction.

The analytic ingredients also have substantial precedents. Okikiolu's spectral-Hessian calculus~\cite[Sec.~4]{Okikiolu2003} supplies the endpoint heat-product and amplitude machinery behind our local symbol analysis. Large-wave-number density response has a long history, including Niklasson's analysis~\cite{Niklasson1974}; its density and kinetic-moment coefficients are developed in Refs.~\cite{Hou2022,Tolias2024,Dornheim2024}. Differential virial and stress identities connect density-matrix derivatives with forces~\cite{Nagy2011,TancogneDejean2024}. These results supply the forward calculus and force identities used below. The inverse step developed here exploits the heat equation to recover every transverse thermal jet from this exact local observation class.

Local observations of nonlocal operators are already known to determine global geometry in fractional inverse problems~\cite{FGKU2021,FKU2024,FKU2026}. In particular, Feizmohammadi, Krupchyk, and Uhlmann~\cite[Remark~1.4]{FKU2026} recover the entire unknown potential, as well as the marked metric and manifold, when the second Cauchy component is the full fractional Schr\"odinger operator. Their Theorem~1.1 uses a different component and assumes local potential agreement. The present observation class consists instead of normalized thermal density and static scalar response at one initially unknown temperature. We establish no ordering of data strength or experimental difficulty between these classes.

Figure~\ref{fig:map} summarizes the proof. Response singularities first identify the local differential coefficients. Its central step then exploits the heat equation: the higher time coefficients of the thermal amplitude are constrained by its spatial jets. This constraint makes the first unknown transverse polynomial visible with a nonzero, dimension-independent Fourier coefficient. The final passage through heat time and spectral projectors gives a local wave map to which the marked inverse theorem of Saksala and Shedlock~\cite{SaksalaShedlock2025} applies.

\section{Observations and exact uniqueness}\label{sec:model}
Let $(M,g)$ be a connected closed smooth manifold of dimension $n\ge2$, and let $Q\in C^\infty(M;\R)$. We use $\Delta_g=\divg\nabla$, so $H=-\Delta_g+Q$ has its canonical bounded-below self-adjoint realization on $L^2(M,dV_g)$ with domain $H^2(M)$. Neither $H$ nor $Q$ is assumed nonnegative. Write $K_t(x,y)$ for its scalar heat kernel relative to $dV_g$, and set
\begin{equation}\label{eq:partition}
Z=\Tr(e^{-\beta H}),\qquad \rho(x)=Z^{-1}K_\beta(x,x),\qquad \beta>0.
\end{equation}
The kinetic coefficient is fixed, and scalar controls have calibrated energy units. Both are part of the model, not quantities recovered from the data.

Let $U\subset M$ be a connected nonempty open set. For real $f,W\in C_c^\infty(U)$, extended by zero to $M$, observe
\begin{equation}\label{eq:data}
\begin{aligned}
\mathcal A(W)&=\frac{\Tr(W e^{-\beta H})}{Z},\\
\chi(f,W)&=-\left.\frac{d}{ds}\right|_{s=0}
\frac{\Tr(W e^{-\beta(H+sf)})}{\Tr(e^{-\beta(H+sf)})}.
\end{aligned}
\end{equation}
The sign makes $\chi$ the positive semidefinite static covariance form, so $\chi(f,f)\ge0$. This is positivity of the response, not a spectral positivity assumption on $H$. Real test data determine its real distribution kernel, and complex tests can subsequently be handled by complex linear extension.

\begin{theorem}[Local thermal data determine the marked system]\label{thm:main}
For $j=1,2$, let $(M_j,g_j,Q_j,\beta_j,U_j)$ satisfy the preceding hypotheses, and let $\varphi:U_1\to U_2$ be a specified smooth diffeomorphism. Identify the data using pullbacks of scalar tests by $\varphi$. Suppose the density forms agree, and the difference of the response kernels is smooth in a neighborhood of the laboratory diagonal. Then $\beta_1=\beta_2$, and there are a global isometry $\Phi:M_1\to M_2$ and $c\in\R$ such that
\begin{equation}\label{eq:conclusion}
\Phi|_{U_1}=\varphi,\qquad Q_1=Q_2\circ\Phi+c.
\end{equation}
In particular, equality of the full data in \eqref{eq:data} suffices. Conversely, \eqref{eq:conclusion} and equal inverse temperatures imply equality of the full data.
\end{theorem}
Smoothness of a kernel here means smoothness as a two-point density in any laboratory coordinates. This property is independent of coordinates and survives the volume conversions used below. Only a possibly small neighborhood of the entire diagonal is needed, not the response away from that neighborhood.

\begin{corollary}[Log partition observations]\label{cor:log}
The same conclusion holds if the observations are instead $-DF(0)$ and $D^2F(0)$, where
\begin{equation}\label{eq:logdata}
F(V)=\log\frac{\Tr(e^{-\beta(H+V)})}{\Tr(e^{-\beta H})},\qquad V\in C_c^\infty(U).
\end{equation}
The Hessian may again be known modulo a smooth kernel near the diagonal.
\end{corollary}
This is a separate sufficient observation class. We never multiply an observed dataset by an unknown $\beta$ to convert it into the other.

For a common notation introduce $a=1$ for \eqref{eq:data}, and $a=\beta$ for \eqref{eq:logdata}. The observed scalar density and thermal amplitude, once the metric has been recovered, are
\begin{equation}\label{eq:amplitude}
C=\frac{a}{Z},\qquad A(x,y)=CK_\beta(x,y),\qquad r(x)=A(x,x).
\end{equation}
All local formulas are homogeneous in the same positive constant $C$. A constant energy shift changes $K_t$ and $Z$ by cancelling factors in both observation classes. This proves the converse and explains why $Q$ cannot be identified absolutely.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_proof_map.pdf}
\caption{Exact inference chain. Potential calibration precedes higher-jet recovery; the wave map is inferred rather than measured. The final marked inverse theorem is due to Saksala and Shedlock~\cite{SaksalaShedlock2025}.}\label{fig:map}
\end{figure}

\section{Local metric and potential calibration}\label{sec:calibration}
\subsection{Response and coordinate densities}
For bounded multiplication by $f$, differentiating the semigroup gives
\[
\left.\frac{d}{ds}\right|_0e^{-\beta(H+sf)}
=-\int_0^\beta e^{-tH}f e^{-(\beta-t)H}\dd t.
\]
Taking traces, using cyclicity, and differentiating the denominator yields the measured scalar kernel
\begin{equation}\label{eq:response}
R(x,y)=C\int_0^\beta K_t(x,y)K_{\beta-t}(y,x)\dd t
-\frac{\beta}{a}r(x)r(y).
\end{equation}
For physical data $R$ represents $\chi$; for log partition data it represents $D^2F(0)$. The rank-one subtraction is smooth. The integral has the usual locally integrable heat-endpoint singularity; no pointwise value on the diagonal is required.

Before the metric is known, fix laboratory coordinates and write $w=\sqrt{\det g}$. The observed coordinate density is $r_{dx}=wr$, and the response is the two-point density $R_{dx}(x,y)=w(x)w(y)R(x,y)$. Its leading coordinate symbol, using $dy$ in the kernel transform, is
\begin{equation}\label{eq:metric}
\sigma_{-2}(R_{dx})(x,\xi)=\frac{2r_{dx}(x)}{g^{ij}(x)\xi_i\xi_j}.
\end{equation}
Indeed, each small-time endpoint contributes the inverse principal symbol of $-\Delta_g$ times the long-time diagonal amplitude. The local coordinate heat kernel includes the factor $w(y)^{-1}$, cancelling one of the two kernel density factors. Both endpoints contribute equally by scalar symmetry. Smooth middle times and the normalization term do not contribute to \eqref{eq:metric}. This is also the leading specialization of the endpoint calculus of Ref.~\cite{Okikiolu2003}.

The density is strictly positive: a connected scalar system has a strictly positive ground state, whose positive thermal weight is a summand of $r$. Thus the ratio in \eqref{eq:metric} determines the cotangent quadratic form, and polarization determines $g$ on $U$. Equal data therefore give a common metric under $\varphi$. Only at this point do we divide $R_{dx}$ by $w(x)w(y)$ and $r_{dx}$ by $w(x)$.

\subsection{The actual midpoint heat amplitude}\label{sec:midpoint}
Work on a relatively compact laboratory patch and a compact neighborhood of its diagonal with unique minimizing geodesics lying inside $U$. Use geodesic midpoint variables
\begin{equation}\label{eq:midpoint}
x=\exp_X(v/2),\qquad y=\exp_X(-v/2),\qquad d(x,y)=|v|_{g_X}.
\end{equation}
Choose a smooth time cutoff $\eta$ equal to one near zero and supported in $[0,\varepsilon)$, where $0<\varepsilon<\beta/3$. Modulo a smooth kernel, \eqref{eq:response} is twice its endpoint with cutoff $\eta$. Define
\begin{equation}\label{eq:actualamplitude}
\begin{aligned}
G_t(v)&=(4\pi t)^{-n/2}e^{-|v|^2/(4t)},\\
\mathcal F(X,v,t)&=\frac{K_t(x,y)}{G_t(v)}\,CK_{\beta-t}(y,x).
\end{aligned}
\end{equation}
Ludewig's strong heat-kernel theorem~\cite[Theorem~1.1]{Ludewig2018} states, on such compact off-cut-locus sets, that for every fixed finite set of spatial derivatives and every $k,N$,
\begin{equation}\label{eq:strong}
\partial_t^k\partial_{X,v}^{\gamma}
\left(\frac{K_t}{G_t}-\sum_{j=0}^Nt^ju_j\right)
=O(t^{N+1-k}).
\end{equation}
Here $u_j=\Phi_j/j!$ in that paper's convention. The long factor stays at positive time, so all of its required derivatives are bounded. These facts give a smooth finite-order extension of $\mathcal F$ to $t=0$, for every requested order. Actual kernel symmetry makes $\mathcal F$ even in $v$. Symmetry of the coefficients is also established in Ref.~\cite[Corollary~3.3]{Ludewig2018}, with an earlier scalar smooth result in Ref.~\cite{Moretti1999}.

Write
\begin{equation}\label{eq:Bdef}
A(X,v)=r(X)+\tfrac12B_X(v,v)+O(|v|^4).
\end{equation}
The standard local coefficients and the diagonal differential identity are
\begin{equation}\label{eq:lowcoeff}
\begin{aligned}
u_0(X,v)&=1+\tfrac1{12}\Ric_X(v,v)+O(|v|^4),\\
u_1(X,0)&=\Scal(X)/6-Q(X),\\
H_yA(X,0)&=-\tfrac14\Delta r-\tr B+Qr.
\end{aligned}
\end{equation}
For the last equality, at the midpoint diagonal the second-order part of $H_y$ is $-\Delta_v+\nabla_X\cdot\nabla_v-\Delta_X/4$. Odd transverse derivatives of the symmetric amplitude vanish; normal coordinates at $X$ eliminate the first-order connection coefficients there.

Since $CK_{\beta-t}=A+tH_yA+O(t^2)$, the amplitude has the finite expansion
\begin{equation}\label{eq:ab}
\begin{aligned}
\mathcal F&=r+a_2(v,v)+O(|v|^4)\\
&\quad+t\{b_0+O(|v|^2)\}+t^2\mathcal R,\\
a_2&=\tfrac12B+\tfrac r{12}\Ric,\\
b_0&=\tfrac r6\Scal-\tfrac14\Delta r-\tr B.
\end{aligned}
\end{equation}
In particular, the two occurrences of $Qr$ cancel before the unknown potential is calibrated. The remainder and any prescribed finite number of derivatives have the bounds obtained from \eqref{eq:strong} by taking enough terms.

\subsection{Second-jet recovery in every dimension}
Define the scalar midpoint Fourier transform by
\begin{equation}\label{eq:qdef}
q(X,\xi)=\int_{T_XM} e^{-i\ip{v}{\xi}}\zeta_X(v)R(x,y)\dd v,
\end{equation}
where $\zeta_X$ is even and equals one near zero, and $dv$ is tangent Lebesgue measure from $g_X$. There is no midpoint Jacobian or half-density factor in \eqref{eq:qdef}. This is a specified transform of the recovered scalar kernel, not an unspecified coordinate Weyl symbol.

For $J_k(v)=\int_0^\infty\eta(t)t^kG_t(v)\dd t$, Gaussian Fourier transformation and a Laplace integral give
\begin{equation}\label{eq:Jk}
\begin{gathered}
\widehat J_k(\xi)=k!|\xi|^{-2k-2}\pmod{S^{-\infty}},\\
|\xi|\ge1.
\end{gathered}
\end{equation}
The removed times are bounded away from zero and give rapid decay. Spatial cutoff changes also give rapid decay. Homogeneous expressions are only high-frequency formulas; one may insert a frequency cutoff near $\xi=0$.

Put $\theta=\xi^\sharp/|\xi|$. Applying \eqref{eq:Jk} to \eqref{eq:ab} gives
\begin{equation}\label{eq:q2}
q_{-2}=2r|\xi|^{-2},\qquad q_{-3}=0,
\end{equation}
\begin{equation}\label{eq:q4}
\begin{aligned}
q_{-4}(X,\xi)=|\xi|^{-4}\bigl[&-8B(\theta,\theta)-\tfrac12\Delta r\\
&+\tfrac{2r}{3}\Scal-\tfrac{4r}{3}\Ric(\theta,\theta)\bigr].
\end{aligned}
\end{equation}
For completeness,
\[
-\partial_{\xi_i}\partial_{\xi_j}|\xi|^{-2}
=2\delta_{ij}|\xi|^{-4}-8\xi_i\xi_j|\xi|^{-6}.
\]
The doubled quadratic amplitude contributes $4\tr a_2-16a_2(\theta,\theta)$ to $|\xi|^4q_{-4}$; the time term contributes $2b_0$. The trace-$B$ terms cancel, giving \eqref{eq:q4}. Since $g$ and $r$ are known, every directional value $B(\theta,\theta)$ is determined, and polarization recovers the symmetric tensor. There is no exceptional denominator in dimension four.

For the uniform three-dimensional noninteracting gas, Hou et al.~\cite[Eqs.~(S3)--(S4)]{Hou2022} obtain the density and kinetic-energy coefficients $2\rho/q^2$ and $8E_{k0}/(3q^4)$ with $\epsilon_k=k^2$ and kinetic-energy density $E_{k0}$. Their Fermi occupation ensemble differs from the normalized one-particle Gibbs ensemble here; the shared ingredient is the flat isotropic momentum-moment mechanism in \eqref{eq:q4}. The Lindhard representation in Ref.~\cite{Tolias2024} provides related momentum-moment context. Equation~\eqref{eq:q4} supplies the precise inhomogeneous scalar-midpoint convention used here, including its curvature correction. It is not obtained by a local-density substitution. The limitations of universal short-wavelength local-density arguments are illustrated in a different observable by Burke, Perdew, and Langreth~\cite{BurkePerdewLangreth1994}.

\subsection{Force balance fixes the local energy gauge}\label{sec:force}
Let $H\phi_k=\lambda_k\phi_k$ be a real orthonormal eigenbasis and $w_k=Ce^{-\beta\lambda_k}$. Expanding the two opposite geodesics in \eqref{eq:midpoint} yields
\begin{equation}\label{eq:orbitalB}
\begin{aligned}
B&=\tfrac12\sum_k w_k(\phi_k\nabla^2\phi_k-d\phi_k\otimes d\phi_k)\\
&=\tfrac14\nabla^2r-\sum_k w_kd\phi_k\otimes d\phi_k.
\end{aligned}
\end{equation}
All derivatives and sums used here converge absolutely and uniformly. Indeed, smoothness of $K_\tau$ and Cauchy--Schwarz give
\begin{equation}\label{eq:spectralbounds}
\norm{\nabla^m\phi_k}_\infty\le C_{m,\tau}e^{\tau\lambda_k},\qquad
\sum_k e^{-\sigma\lambda_k}=\norm{e^{-\sigma H/2}}_{\rm HS}^2<\infty.
\end{equation}
For each fixed derivative order choose $2\tau<\beta$. Exponential decay then dominates all products, and also any fixed polynomial in $\lambda_k$. The finitely many negative eigenvalues cause no difficulty.

The differential virial mechanism is established in the density-matrix and force-balance literature. Nagy~\cite[Eqs.~(25)--(32)]{Nagy2011} uses an even midpoint density-matrix expansion for spherically symmetric systems, while Tancogne-Dejean et al.~\cite[Eqs.~(4)--(6)]{TancogneDejean2024} separate momentum-stress and interaction forces. In our scalar noninteracting setting, its curved form follows directly from \eqref{eq:orbitalB}. Using
\[
\Delta\phi_k=(Q-\lambda_k)\phi_k,\qquad
\divg\nabla^2\phi_k=d\Delta\phi_k+\Ric(\nabla\phi_k,\cdot),
\]
one obtains, with the gradient--Hessian product terms cancelling,
\begin{equation}\label{eq:forceproof}
\begin{aligned}
\divg B
&=\tfrac12\sum_k w_k\{\phi_kd\Delta\phi_k
-(\Delta\phi_k)d\phi_k\\
&\hspace{4.5em}+\phi_k\Ric(\nabla\phi_k,\cdot)\}\\
&=\tfrac12r\,dQ+\tfrac14\Ric(\nabla r,\cdot).
\end{aligned}
\end{equation}
Consequently
\begin{equation}\label{eq:force}
r\,dQ=2\divg B-\tfrac12\Ric(\nabla r,\cdot).
\end{equation}
The positive density permits division. Equal data give equal $dQ$, so the two existing potentials differ by one constant on connected $U$. No simple-connectedness assumption is needed. Shift one global operator by this constant to make the local operators agree. The normalized observations are unchanged; the normalization constant $C$ changes consistently with \eqref{eq:amplitude}. We use this fixed local gauge for the rest of the proof.

\section{Recovery of every thermal jet}\label{sec:jets}
\subsection{The polynomial endpoint identity}
\begin{lemma}[Polynomial Gaussian endpoint]\label{lem:polynomial}
Let $P_d$ be a homogeneous polynomial of degree $d$ on $\R^n$, and let $\eta\in C_c^\infty([0,\infty))$ equal one near zero. Define
\begin{equation}\label{eq:endpoint}
\cE_\eta(P_d)(v)=2\int_0^\infty\eta(t)G_t(v)e^{-t\Delta_v}P_d(v)\dd t.
\end{equation}
The exponential means the finite sum $\sum_{k=0}^{\lfloor d/2\rfloor}(-t)^k\Delta_v^k/k!$. With Fourier phase $e^{-iv\cdot\xi}$,
\begin{equation}\label{eq:polynomialFT}
\widehat{\cE_\eta(P_d)}(\xi)
=2(-2i)^dP_d(\xi)\int_0^\infty\eta(t)t^de^{-t|\xi|^2}\dd t.
\end{equation}
Its leading high-frequency term is
\begin{equation}\label{eq:firstnew}
2(-2i)^d d!\,\frac{P_d(\xi)}{|\xi|^{2d+2}}.
\end{equation}
In particular, a nonzero $P_d$ is not invisible modulo a smooth kernel near $v=0$, in any dimension.
\end{lemma}
\begin{proof}
Introduce a formal generating variable $z$. Gaussian integration gives
\[
\int e^{-iv\cdot\xi}G_t(v)e^{-t\Delta_v}e^{v\cdot z}\dd v
=e^{-t|\xi|^2-2it\xi\cdot z}.
\]
Apply $P_d(\partial_z)$ at zero; this uses only finitely many Gaussian moments and gives $(-2it)^dP_d(\xi)e^{-t|\xi|^2}$. For each term, Gaussian scaling bounds its spatial $L^1$ norm by $C_dt^{d/2}$, integrable at zero on the time support of $\eta$. Thus Fubini proves \eqref{eq:polynomialFT}. The full positive-time Laplace integral equals $d!|\xi|^{-2d-2}$ for $\xi\ne0$; its difference from the cutoff integral is rapidly decreasing at large $|\xi|$, with all derivatives. This proves \eqref{eq:firstnew}.

Away from zero, the finite-time Gaussian integral is smooth and rapidly decreasing, including derivatives. If it were also smooth near zero it would be a Schwartz function, contradicting the nonzero homogeneous term \eqref{eq:firstnew}. This establishes the last statement.
\end{proof}
For even $d$, the coefficient on a unit covector is $(-1)^{d/2}2^{d+1}d!P_d(\theta)|\xi|^{-d-2}$. The result does not define backward heat flow on a general smooth function. Its finite polynomial nature is essential.

\subsection{A finite derivative estimate}\label{sec:finiteestimate}
\begin{lemma}[Endpoint order from transverse vanishing]\label{lem:estimate}
Let $a(X,v,t)$ be supported in a fixed compact $v$-set, smooth for $t>0$, with uniformly bounded spatial derivatives through every finite order requested below. Suppose it vanishes to transverse order $r_0\ge0$, uniformly in $X,t$, including the midpoint derivatives in use. For integer $k\ge0$, put
\[
I(X,v)=\int_0^\varepsilon t^kG_t(v)a(X,v,t)\dd t.
\]
Then its localized Fourier transform has symbol order at most $-2k-r_0-2$. For fixed multi-indices $\alpha,\gamma$,
\begin{equation}\label{eq:estimate}
\begin{gathered}
|\partial_X^\gamma\partial_\xi^\alpha\widehat I(X,\xi)|
\le C_{\alpha,\gamma}|\xi|^{-2k-r_0-2-|\alpha|},\\
|\xi|\ge1,
\end{gathered}
\end{equation}
provided sufficiently many of the stated finite spatial bounds hold.
\end{lemma}
\begin{proof}
Work in a fixed smooth tangent frame and its dual over a compact midpoint patch. The metric norms and coordinate norms are uniformly equivalent there. It suffices first to take $\alpha=\gamma=0$. Set $\rho=|\xi|$. On $0<t<\min(\varepsilon,\rho^{-2})$, Taylor vanishing and Gaussian scaling give $\norm{G_ta}_{L^1}\le Ct^{r_0/2}$, so the integral is $O(\rho^{-2k-r_0-2})$.

On the remaining interval integrate by parts $N$ times along the unit vector $\xi/\rho$ in $v$. The Leibniz rule gives
\begin{equation}\label{eq:L1derivative}
\norm{\partial_v^N(G_ta)}_{L^1}\le C_Nt^{(r_0-N)/2}.
\end{equation}
If $j\le r_0$ derivatives strike the amplitude, it vanishes to order $r_0-j$; Gaussian scaling supplies the asserted exponent. If $j>r_0$, boundedness supplies $t^{-(N-j)/2}\le t^{(r_0-N)/2}$ for $0<t\le1$. We may decrease $\varepsilon$ to at most one. Choosing the integer $N>2k+r_0+2$ bounds the remaining integral by
\[
C\rho^{-N}\int_{\rho^{-2}}^\varepsilon t^{k+(r_0-N)/2}\dd t
\le C'\rho^{-2k-r_0-2}.
\]
For bounded $\rho$ the estimate follows from an enlarged constant. A derivative $\partial_\xi^\alpha$ inserts $(-iv)^\alpha$, raising the amplitude's vanishing order to $r_0+|\alpha|$. Choose
\[
N>2k+r_0+2+|\alpha|.
\]
Midpoint derivatives on the amplitude preserve this vanishing order. They also differentiate the metric in $G_t$ and the tangent-volume density. Each such derivative contributes a polynomial in $v/\sqrt t$ with uniformly bounded smooth coefficients, times the Gaussian. Further $v$ derivatives cost at most $t^{-1/2}$ each. Polynomial factors are absorbed by a slightly wider Gaussian, so the same bound \eqref{eq:L1derivative} holds with $r_0$ replaced by $r_0+|\alpha|$. No extra negative power of $t$ is introduced by midpoint differentiation. Repeating the split proves \eqref{eq:estimate}.

The constants depend on the fixed patch, uniform metric ellipticity, the finitely many metric and amplitude derivatives just used, and the derivative orders. They are independent of $t$ and $\xi$. Derivatives of a cutoff supported away from $v=0$ give smooth rapidly decreasing terms.
\end{proof}
This is a finite-order version of the endpoint estimates underlying Okikiolu's calculus~\cite[Eqs.~(4.17)--(4.18), Lemmas~4.1--4.3]{Okikiolu2003}. We have included the argument to specify exactly what is needed for the constrained inverse step.

\subsection{The first new jet on a curved background}\label{sec:curved}
\begin{proposition}[Curved first-new-jet reduction]\label{prop:curved}
After the local gauge alignment in Section~\ref{sec:force}, let $D=A_1-A_2$ in common midpoint variables. Suppose all its transverse jets below an even degree $d$ vanish as smooth fields on $U$, and write
\[
D(X,v)=P_d(X,v)+O(|v|^{d+1}),
\]
where $P_d$ is homogeneous of degree $d$. Then the first possible homogeneous response-difference term is \eqref{eq:firstnew}, with $P_d=P_d(X,\cdot)$. Every remaining term has strictly lower Fourier order. Consequently a smooth response difference implies $P_d=0$.
\end{proposition}
\begin{proof}
Choose a common convex laboratory patch and $\varepsilon<\min(\beta_1,\beta_2)/3$. The two short-time heat coefficients agree locally, because the operators agree on every short connecting geodesic. By \eqref{eq:strong}, their short heat quotients differ by $O(t^N)$, with every requested finite collection of spatial derivatives, for every $N$. Their difference in the response endpoint therefore integrates to a smooth kernel. Explicitly, for $L$ spatial derivatives it suffices to take
\begin{equation}\label{eq:CL}
N>\frac{n+L-2}{2},
\end{equation}
since the differentiated integrand is bounded by $Ct^{N-n/2-L/2}$. This proves smoothness of the same actual integrated difference, separately at each $L$; it does not assert equality of the global short-time kernels.

We can therefore use one common short heat quotient. The long-factor difference has the finite Taylor expansion
\begin{equation}\label{eq:longTaylor}
C_1K^1_{\beta_1-t}-C_2K^2_{\beta_2-t}
=\sum_{k<K}\frac{t^k}{k!}H_y^kD+t^K R_K.
\end{equation}
Its required derivatives are uniformly bounded, since both heat times stay positive. Choose $K=d/2+1$, and expand the common short quotient through degree $K-1$. The coefficient of $t^j$, $j<K$, is
\begin{equation}\label{eq:aj}
a_j(X,v)=\sum_{l+k=j}\frac{u_l(X,v)}{k!}H_y^kD(X,v).
\end{equation}
The total time remainder has the form $t^K$ times an amplitude with all finite spatial bounds needed in Lemma~\ref{lem:estimate}. With $r_0=0$ and $b$ frequency derivatives, take $N_v>2K+2+b=d+4+b$ integrations by parts. Its symbol order is at most $-2K-2=-d-4$.

It remains to identify the lowest transverse terms of \eqref{eq:aj}. At $v=0$, the only part of $H_y$ lowering transverse order by two is $-\Delta_v$, with the metric $g_X$ frozen. Every midpoint derivative loses no transverse order. A mixed midpoint--transverse derivative loses at most one; a first-order term loses at most one; multiplication loses none. The difference between the transverse second-order coefficient and its value at $v=0$ vanishes to order one, so it also loses at most one. This gives the filtered identity
\begin{equation}\label{eq:filtered}
[H_y^kD]_{d-2k}=(-\Delta_v)^kP_d,\qquad 0\le2k\le d.
\end{equation}
Indeed, if a function starts in transverse degree $m\ge2$, its degree $m-2$ component after applying $H_y$ is precisely $-\Delta_v$ of its degree-$m$ component. All other terms start in degree at least $m-1$. Apply this fact successively with $m=d,d-2,\ldots$. Lower jets and their midpoint derivatives vanish identically as smooth fields, so differentiating in $X$ cannot produce a missing lower jet. This proves \eqref{eq:filtered} by induction on $k$; it does not require coefficients to be constant away from the diagonal.

Because $u_0(X,0)=1$, the degree $d-2j$ component of $a_j$ is $(-\Delta_v)^jP_d/j!$. Terms with $l>0$ have transverse degree at least $d-2j+2$. After subtraction of the displayed component, $a_j$ vanishes to order at least $d-2j+1$. For $b$ frequency derivatives, Lemma~\ref{lem:estimate} now requires $N_v>d+3+b$ and bounds this spatial remainder's endpoint contribution by symbol order $-d-3$. Thus the only order $-d-2$ block is precisely
\[
2\int\eta(t)G_t(v)\sum_{j=0}^{d/2}\frac{t^j}{j!}(-\Delta_v)^jP_d(v)\dd t.
\]
Lemma~\ref{lem:polynomial} gives \eqref{eq:firstnew}. A localized smooth response difference has rapidly decreasing Fourier transform. The coefficient is nonzero on some ray unless $P_d=0$, proving the proposition.
\end{proof}
Each application uses only finite truncations and finitely many derivative bounds. For a stronger target remainder order one increases those finite choices; no single $C^1$ or $C^L$ remainder is declared $C^\infty$.

The degree-zero jets already agree because $r_1=r_2$, and the degree-two jets agree by local calibration. Symmetry removes odd degrees. Applying Proposition~\ref{prop:curved} successively at degrees $4,6,\ldots$ therefore identifies every transverse jet of $A$. Their equality as smooth midpoint fields also identifies mixed midpoint derivatives. The change of variables \eqref{eq:midpoint} then gives every diagonal spatial jet in the original $(x,y)$ coordinates.

This is not a spatial analyticity argument. A smooth function can vanish to infinite order on the diagonal without vanishing away from it. The next section resolves spectral projectors before invoking elliptic unique continuation.

\section{Temperature and global geometry}\label{sec:global}
\subsection{Heat time identifies the temperature}
For each fixed $x\in U$ and spatial multi-index $\alpha$, consider
\begin{equation}\label{eq:Jtime}
J_{j,\alpha}(s,x)=C_j\partial_y^\alpha K^j_{\beta_j+s}(x,y)|_{y=x},\qquad s>-\beta_j.
\end{equation}
The local operators now agree. Since $\partial_s K=-H_yK$, all derivatives at $s=0$ in \eqref{eq:Jtime} agree by equality of the spatial jets. The differentiated spectral series is normally convergent on compact subsets of complex heat times with positive real part: \eqref{eq:spectralbounds} supplies an exponential margin absorbing both spatial derivatives and polynomial eigenvalue factors. Thus these functions are holomorphic there and real analytic in $s$.

The identity theorem identifies \eqref{eq:Jtime} on the common real interval $s> -\min(\beta_1,\beta_2)$. If $\beta_1<\beta_2$, take $\alpha=0$ and let $s\downarrow-\beta_1$. The first diagonal kernel diverges as
\[
C_1[4\pi(\beta_1+s)]^{-n/2},
\]
whereas the second remains at a positive heat time. This contradiction proves $\beta_1=\beta_2=\beta$. Comparing the leading diagonal coefficient as $\beta+s\downarrow0$ then proves $C_1=C_2$ in the chosen local energy gauge. Dividing by this common positive constant identifies all diagonal spatial derivatives of the actual kernels $K^j_t$, at every $t>0$.

This step uses analytic continuation in inferred heat time. It is neither a change of the physical temperature during the experiment nor an assumption of spatial analyticity.

\subsection{Recovery of local spectral projectors}
Let $E^j_\lambda(x,y)$ denote the orthogonal spectral-projector kernel for a distinct eigenvalue $\lambda$. Choose a nonzero nonnegative $\psi\in C_c^\infty(U)$. The common diagonal heat data give
\begin{equation}\label{eq:positiveLaplace}
\begin{aligned}
\int_U\psi(x)K^j_t(x,x)\dd V_g(x)&=\sum_\lambda e^{-t\lambda}a^j_\lambda,\\
a^j_\lambda&=\int_U\psi E^j_\lambda(x,x)\dd V_g>0.
\end{aligned}
\end{equation}
Strict positivity follows from elliptic unique continuation: an entire eigenspace cannot vanish on the nonempty open set where $\psi>0$. The series converges absolutely at every $t>0$ and is bounded below in spectral support.

Uniqueness of this discrete exponential series identifies the distinct eigenvalues and weights. Explicitly, the least eigenvalue is recovered from minus the large-$t$ logarithmic slope; multiplying by its exponential gives its positive coefficient. Subtract that term and iterate over the discrete spectrum. Absolute convergence at one positive time controls every residual tail, so the argument does not assume a finite spectrum.

Apply the same uniqueness to each known diagonal spatial derivative. Once the eigenvalues are common, positivity is no longer needed: the least nonzero coefficient of a difference series is isolated by the same exponential rescaling, with the absolutely summable tail tending to zero. Hence
\begin{equation}\label{eq:projectorjets}
\partial_y^\alpha E^1_\lambda(x,y)|_{y=x}
=\partial_y^\alpha E^2_\lambda(x,y)|_{y=x}
\end{equation}
for every $\alpha,x,\lambda$.

For fixed $x$ and $\lambda$, the difference of the projector columns solves the common equation $(H_y-\lambda)u=0$ on $U$, and \eqref{eq:projectorjets} makes it vanish to infinite order at $y=x$. Strong elliptic unique continuation~\cite{Aronszajn1957} therefore gives $u=0$ near $x$ and then throughout connected $U$. Smooth real coefficients satisfy the local hypotheses, and overlapping coordinate neighborhoods give the continuation on $U$. Consequently
\begin{equation}\label{eq:localprojectors}
E^1_\lambda(x,y)=E^2_\lambda(x,y),\qquad (x,y)\in U\times U.
\end{equation}
Restriction to $U$ is injective on an eigenspace by the same unique continuation theorem. Therefore the rank of the restricted finite-rank kernel equals the multiplicity. Factoring it recovers restricted orthonormal eigenfunctions up to the orthogonal basis changes intrinsic to each eigenspace. This is the inverse interior spectral framework discussed, with quantitative hypotheses, by Lu~\cite{Lu2025}; none of those quantitative estimates is pulled back through our preceding continuation steps.

\subsection{The marked wave endpoint}\label{sec:wave}
To ensure that the final isometry extends the specified $\varphi$, construct the complete local wave source-to-solution map from \eqref{eq:localprojectors}. For each real eigenvalue put
\begin{equation}\label{eq:wavefactor}
s_\lambda(t)=\begin{cases}
\sin(t\sqrt\lambda)/\sqrt\lambda,&\lambda>0,\\
t,&\lambda=0,\\
\sinh(t\sqrt{-\lambda})/\sqrt{-\lambda},&\lambda<0.
\end{cases}
\end{equation}
For a fixed finite time interval $[0,T]$ and a common lower spectral bound, $|s_\lambda(t)|\le C_T$ uniformly in $\lambda$. For laboratory tests $f,W$, extended by zero, orthogonality and Cauchy--Schwarz give
\begin{equation}\label{eq:wavebound}
\begin{aligned}
\sum_\lambda |s_\lambda(t)\ip{E_\lambda f}{W}|
&\le C_T\sum_\lambda\norm{E_\lambda f}_2\norm{E_\lambda W}_2\\
&\le C_T\norm f_2\norm W_2.
\end{aligned}
\end{equation}
The common metric on $U$ identifies both test norms and pairings. Thus the common restricted kernels determine the same weak retarded propagator on $U$. For a smooth compactly supported time-dependent source $F$, the zero-initial-data wave solution is
\[
u(t)=\int_0^t\sum_\lambda s_\lambda(t-s)E_\lambda F(s)\dd s.
\]
Bound~\eqref{eq:wavebound}, integrated in $s$, justifies the weak sum and convolution and proves equality of the restricted solutions. Standard wave regularity makes these solutions smooth for such $F$, so weak equality gives pointwise equality. Positive, zero, and negative eigenvalues are all included; no positivity assumption on $H$ has been inserted.

Saksala and Shedlock~\cite[Hypothesis~1 and Theorem~1.1]{SaksalaShedlock2025} prove that equality of these local maps on a nonempty open observation set determines a complete connected smooth manifold and its magnetic Schr\"odinger coefficients up to a global isometry extending the prescribed observation-set diffeomorphism and the stated magnetic gauge. Our closed scalar systems satisfy their hypotheses. Take both magnetic one-forms to be zero. Their unitary gauge $\kappa$ then has $d\kappa=0$ and equals one on $U$, hence is identically one by connectedness. Their theorem gives a global isometry extending $\varphi$ and equality of the gauge-aligned scalar potentials. Undoing the earlier constant energy shift proves Theorem~\ref{thm:main} and Corollary~\ref{cor:log}.

The wave map was obtained from the thermal-derived projectors, not added to the experimental data. The global wave inverse result and the general nonlocal-data-to-evolution architecture receive their established attribution~\cite{FGKU2021,FKU2026,SaksalaShedlock2025}.

\section{Conditional recovery from bounded response frequencies}\label{sec:finiteband}
The exact theorem and a bounded-frequency experiment have different premises. We now assume the laboratory metric, a local orthonormal frame, and the midpoint coordinates are already calibrated. No stability of that calibration is claimed. The target is an averaged second thermal tensor, not the global metric or temperature. We use physical response data, so $a=1$.

Choose a nonnegative $\phi\in C_c^\infty(U)$ with $\int\phi\,dV_g=1$ on a convex laboratory patch and the even transverse cutoff of \eqref{eq:qdef}. For a fixed unit vector $\theta$ in the frame define
\begin{equation}\label{eq:averages}
\begin{aligned}
q_\phi(\lambda,\theta)&=\int\phi(X)q(X,\lambda\theta_X)\dd V_g(X),\\
r_\phi&=\int\phi r\dd V_g,\qquad
B_\phi(\theta)=\int\phi B(\theta_X,\theta_X)\dd V_g,\\
d_\phi(\theta)&=\int\phi\left(-\tfrac12\Delta r+\tfrac{2r}{3}\Scal
-\tfrac{4r}{3}\Ric(\theta_X,\theta_X)\right)\dd V_g.
\end{aligned}
\end{equation}
The response coefficient is $c_\phi(\theta)=-8B_\phi(\theta)+d_\phi(\theta)$. Spatial averaging avoids assuming access to a delta-function detector at the midpoint.
Both density quantities can be measured without differentiating noisy density values. Indeed, $r_\phi=\mathcal A(\phi)$, and integration by parts gives
\begin{equation}\label{eq:densitycorrectiontest}
\begin{aligned}
d_\phi(\theta)&=\mathcal A(W_{\phi,\theta}),\\
W_{\phi,\theta}&=-\tfrac12\Delta\phi+
\phi\left(\tfrac23\Scal-\tfrac43\Ric(\theta_X,\theta_X)\right).
\end{aligned}
\end{equation}
The test is smooth and compactly supported because $\phi$ is, and its coefficients are known under the geometry-calibration assumption. Thus the correction error below can be budgeted as a density-observation error.

\begin{proposition}[Finite remainder for the actual response]\label{prop:bandexpansion}
For each fixed system, patch, frame, and cutoffs there is a finite $M$ such that, uniformly on unit directions and $\lambda\ge1$,
\begin{equation}\label{eq:bandexpansion}
q_\phi(\lambda,\theta)=\frac{2r_\phi}{\lambda^2}
+\frac{c_\phi(\theta)}{\lambda^4}+e(\lambda,\theta),
\qquad |e(\lambda,\theta)|\le M\lambda^{-6}.
\end{equation}
A common known $M$ for a class is an additional quantitative hypothesis, not a consequence of smoothness alone.
\end{proposition}
\begin{proof}
The actual amplitude $\mathcal F$ is even in $v$. Taylor expand its time-zero term through transverse degree two, its time-one coefficient through degree zero, and leave the time-two remainder unexpanded. The omitted transverse orders are respectively four and two, rather than three and one, by evenness. Lemma~\ref{lem:estimate} assigns order $-6$ to each remainder: $(k,r_0)=(0,4),(1,2),(2,0)$. More than six transverse integrations by parts suffice for the undifferentiated bound. The finite spatial derivative bounds follow from \eqref{eq:strong} and positive-time regularity. The cutoff, middle-time, and rank-one contributions are smooth compact kernels and have a finite order-$-6$ seminorm. Integrating against $\phi$ gives \eqref{eq:bandexpansion}. This proof exhibits what $M$ depends on, but supplies no numerical bound for an arbitrary unknown manifold.
\end{proof}

\begin{theorem}[Two bounded-frequency estimators]\label{thm:band}
Suppose \eqref{eq:bandexpansion} holds with a known $M\ge0$. At the sampled frequencies observe
\[
y_s=h_s q_\phi(s,\theta)+\nu_s,\qquad
|\nu_s|\le\delta,\quad |h_s|\ge h_*>0,
\]
where the gains are known exactly. Put $z_s=y_s/h_s$ and $\epsilon=\delta/h_*$. Suppose $|\widetilde r-r_\phi|\le\eta_r$ and $|\widetilde d-d_\phi(\theta)|\le\eta_d$. For $1\le\lambda\le\Lambda$, the density-subtracted estimator
\begin{equation}\label{eq:singleest}
\widehat c_r=\lambda^4\left(z_\lambda-\frac{2\widetilde r}{\lambda^2}\right)
\end{equation}
satisfies
\begin{equation}\label{eq:singlebound}
|\widehat c_r-c_\phi|\le
\frac{M}{\lambda^2}+\epsilon\lambda^4+2\eta_r\lambda^2.
\end{equation}
Alternatively, if $1\le\lambda$ and $2\lambda\le\Lambda$, no density estimate is needed for
\begin{equation}\label{eq:twoest}
\widehat c_2=\frac43\lambda^4(z_\lambda-4z_{2\lambda}),
\end{equation}
which obeys
\begin{equation}\label{eq:twobound}
|\widehat c_2-c_\phi|\le
\frac{17M}{12\lambda^2}+\frac{20}{3}\epsilon\lambda^4.
\end{equation}
In either case $\widehat B_\phi=(\widetilde d-\widehat c)/8$ has error at most one eighth of the corresponding right side plus $\eta_d/8$.
\end{theorem}
\begin{proof}
Write $z_s=2r_\phi s^{-2}+c_\phi s^{-4}+e_s+n_s$, with $|n_s|\le\epsilon$. Substitution into \eqref{eq:singleest} leaves $\lambda^4(e_\lambda+n_\lambda)+2\lambda^2(r_\phi-\widetilde r)$. In \eqref{eq:twoest} the density cancels exactly and the error is
\[
\tfrac43\lambda^4(e_\lambda-4e_{2\lambda}+n_\lambda-4n_{2\lambda}).
\]
The remainder coefficient is $\frac43(1+4/64)=17/12$, and the noise coefficient is $\frac43(1+4)=20/3$. The triangle inequality proves both estimates and the tensor conclusion. No stochastic independence is assumed.
\end{proof}
The density-subtracted estimator uses the already-observed density and is preferable when its error is negligible. The two-scale alternative is ordinary Richardson cancellation, with worse noise constants but no use of $\widetilde r$. Extrapolation and its noise amplification are established numerical mechanisms; related polynomial error analysis appears in Ref.~\cite{MohammadipourLi2025}. The response-specific content here is the actual curved coefficient, the parity-controlled remainder, and the measurement assumptions, not a new general extrapolation method.

With exact density and $M,\epsilon>0$, the continuous minimizer of the bound in \eqref{eq:singlebound} before bandwidth clipping is
\[
\lambda_*=(M/(2\epsilon))^{1/6}.
\]
Clip it to $[1,\Lambda]$. If unclipped, the coefficient bound is $3\,2^{-2/3}M^{2/3}\epsilon^{1/3}$. For \eqref{eq:twobound} replace $M$ by $17M/12$, $\epsilon$ by $20\epsilon/3$, and the upper limit by $\Lambda/2$. These optimize the stated envelopes, not a minimax risk over thermal systems. Increasing frequency at fixed noise can worsen the error. For $\epsilon=\eta_r=0$ the single-sample bound decreases to $M/\Lambda^2$; zero $M$ and other endpoint cases can be handled directly from the displayed bounds.

Averaging tensor components in the fixed frame, $n$ coordinate directions and $n(n-1)/2$ directions $(e_i+e_j)/\sqrt2$ suffice. If all directional errors are at most $E$, polarization gives diagonal errors at most $E$ and off-diagonal errors at most $2E$. Consequently
\begin{equation}\label{eq:tensorbound}
\|\widehat B_\phi-B_\phi\|_F\le\sqrt{n(4n-3)}\,E.
\end{equation}
This concerns a frame-dependent averaged tensor on a specified patch. It does not invert the divergence in the force identity, reconstruct $Q$ stably, or continue the heat kernel.

\subsection{Relation to finite scalar response tests}\label{sec:pairtests}
The real quantity $q_\phi(\lambda,\theta)$ is a smooth compact pair-test of $R$, not a single scalar-control observation. In midpoint variables set
\[
dV_g(x)dV_g(y)=J(X,v)\,dV_g(X)\dd v.
\]
The corresponding pair-test is $\phi(X)\zeta_X(v)\cos(\lambda\theta\cdot v)/J(X,v)$, extended by zero outside its compact midpoint support. It can be approximated uniformly by finite sums $\Psi_N(x,y)=\sum_{j=1}^N b_j f_j(x)W_j(y)$ with smooth compact laboratory tests. For example, a finite tensor-product partition of unity on a containing coordinate rectangle gives uniform approximation of every continuous compact pair-test, with cutoffs keeping support inside $U\times U$.

The scalar heat kernel is positive. Semigroup composition and trace normalization therefore give
\begin{equation}\label{eq:L1response}
\int_{M\times M}|R(x,y)|\dd V_g(x)\dd V_g(y)\le2\beta.
\end{equation}
Indeed, the integral of the positive Duhamel term is $\beta$, and the integral of the rank-one term is also $\beta$. Thus a pair-test approximation with uniform error $\eta$ changes the response value by at most $2\beta\eta$. If each measured $\chi(f_j,W_j)$ has absolute error at most $\sigma$, the additional error is at most $\sigma\sum_j|b_j|$. A known upper bound on $\beta$ makes the synthesis bound usable without already knowing the temperature. For clarity, consider a gain applied after test synthesis. If
\[
D_s=2\beta_{\max}\eta_s+\sigma\sum_j|b_j|
\]
bounds the synthesis and elementary-test errors, and downstream additive noise is at most $\delta_{\mathrm{raw},s}$, the raw and normalized budgets are respectively
\begin{equation}\label{eq:gainledger}
\begin{aligned}
|\nu_s|&\le |h_s|D_s+\delta_{\mathrm{raw},s},\\
|z_s-q_\phi(s,\theta)|&\le D_s+\frac{\delta_{\mathrm{raw},s}}{|h_s|}.
\end{aligned}
\end{equation}
A common bound on the second expression may be used directly as $\epsilon$ in the estimator proof. The synthesis error must not be divided by the gain a second time. Other acquisition orderings require their own error ledger.

This realization is existential, without a bound on the required number or norm of scalar tests. A cutoff on midpoint frequency is not a hard spectral cutoff on the individual compactly supported controls and detectors. The gain model above is an explicit assumption about these measured pair-test values; arbitrary instrumental blur need not act diagonally in midpoint frequency. Unknown gains or uncertain geometry require additional error estimates.

\subsection{Why arbitrary smooth backgrounds defeat the estimate}\label{sec:nuisance}
The exact uniqueness theorem tolerates any additive smooth response kernel. A finite-band bound cannot use that same unrestricted nuisance class. To see this, choose an even compactly supported locally integrable endpoint kernel $K(v)$ whose order-$-4$ coefficient is nonzero. Such a kernel is supplied by a degree-two polynomial in Lemma~\ref{lem:polynomial}. Let $\rho_\tau$ be an even smooth compact approximate identity. The kernel
\[
K_\tau=K-K*\rho_\tau
\]
has the same singular coefficient, because the subtracted term is smooth. Yet $\|K_\tau\|_{L^1}\to0$, so its Fourier transform tends uniformly to zero on every bounded frequency set (indeed uniformly on all frequencies in absolute, unrescaled norm). Supports can be chosen inside the transverse patch. Multiplication by a smooth midpoint weight gives the same averaged observation example.

Thus no uniform stability modulus for that singular coefficient can hold over an unrestricted smooth-nuisance class in this band-data norm. This example is about response kernels with a nuisance; it does not construct two distinct physical thermal systems. It is an instability statement, not exact nonuniqueness from a noiseless continuous band: the transform on each fixed ray is entire in scalar frequency, so exact interval values determine its continuation on that ray. The quantitative theorem requires the nuisance to be absent, subtracted, or included in a known order-$-6$ bound $M$ or a bounded measurement error. Smoothness by itself supplies no uniform such number.

\subsection{A closed torus with an explicit remainder bound}\label{sec:torus}
A global flat example supplies a genuine thermal system for which a finite $M$ can be written explicitly. Take $M=\mathbb T^n=(\mathbb R/2\pi\mathbb Z)^n$, $n\ge2$, with the flat metric, $Q=0$, and a specified $\beta>0$. Observe on all of $M$. Put $V=(2\pi)^n$, $w_m=e^{-\beta m^2}$, and $Z_1=\sum_{m\in\mathbb Z}w_m$. For integer $k\ge1$ along the first coordinate the response multiplier is
\begin{equation}\label{eq:torusresponse}
q_k=\frac1{VZ_1}\sum_{m\in\mathbb Z}
\begin{cases}
\dfrac{w_m-w_{m+k}}{(m+k)^2-m^2},&(m+k)^2\ne m^2,\\[4pt]
\beta w_m,&(m+k)^2=m^2.
\end{cases}
\end{equation}
The other coordinates cancel against the partition function. The density is $r=1/V$, the target is $B_{11}=-(VZ_1)^{-1}\sum m^2w_m$, and $c=-8B_{11}$. These global Fourier values are obtained directly from $q_k=2\chi(\cos kx_1,\cos kx_1)/V$. They are not the local cutoff values in \eqref{eq:averages}. Because the model and $\beta$ are specified, $B_{11}$ is already computable: this is a genuine thermal-model remainder and acquisition certificate, not a further unknown-system identification theorem.

\begin{proposition}[Explicit torus envelope]\label{prop:torus}
For every integer $k\ge1$,
\[
\left|q_k-\frac{2r}{k^2}-\frac{c}{k^4}\right|\le\frac{M_\beta}{k^6},
\]
where the following finite constant suffices:
\begin{equation}\label{eq:torusM}
M_\beta=\frac{640\sum_m m^4w_m+2048\sum_m|m|^5w_m
+1728e^{-3}\beta^{-2}}{VZ_1}.
\end{equation}
Hence Theorem~\ref{thm:band} applies to these integer samples, with $d_\phi=0$ and exact density. The admissible integer must be selected within the frequency cap; the continuous optimum is only a guide.
\end{proposition}
\begin{proof}
Pair the terms in \eqref{eq:torusresponse}. For $m\ne\pm k/2$ the summand becomes
\[
w_m\left(\frac1{k^2+2km}+\frac1{k^2-2km}\right).
\]
For even $k$ the omitted indices contribute $(\beta+k^{-2})e^{-\beta k^2/4}$ in total, including both nonresonant pieces. On $|m|\le k/4$, subtraction of $2/k^2+8m^2/k^4$ leaves
\[
\frac{32m^4}{k^4(k^2-4m^2)},
\]
whose absolute value is at most $(128/3)m^4/k^6$. On the nonresonant tail $|m|>k/4$, integrality gives $|k^2\pm2km|\ge k$. Multiplying the absolute residual by $k^6$ and using $k<4|m|$ bounds it by $2048|m|^5+640m^4$, times $w_m$. At the two resonant indices, the residual is $(\beta-7/k^2)e^{-\beta k^2/4}$. Its absolute value times $k^6$ is bounded by $\beta k^6e^{-\beta k^2/4}$ plus $56$ times the sum of $m^4w_m$ at those indices. The low, tail, and resonant sets are disjoint, and $640$ dominates their three fourth-moment coefficients. Finally
\[
\sup_{s\ge0}\beta s^6e^{-\beta s^2/4}
=1728e^{-3}\beta^{-2}.
\]
Summation proves \eqref{eq:torusM}. All moment series converge absolutely. The bound is deliberately conservative, not a sharp torus asymptotic constant.
\end{proof}

\section{Diagnostics and formal scope}\label{sec:checks}
\subsection{Exact algebra and finite numerical checks}
The reproducibility record includes three independently rerun scientific programs from the retained source. Exact rational calculations verify 3,276 power/log coefficient blocks, including 2,418 logarithmic residue comparisons; 147 coordinate-polynomial blocks; and 3,543 Gaussian monomial identities in dimensions two, four, and six through degree eight. Five rational-matrix examples check the absolute second-jet symbol, with 90 exact Hessian entries. These are finite diagnostic ranges, not an all-degree proof.

Duhamel quadrature with Mehler kernels tests anisotropic second-jet recovery in dimensions two and four. A round unit $S^4$ computation sums heat-kernel spectral series, then integrates their product independently. Figure~\ref{fig:diagnostics} displays the retained tensor errors as the sampling radius decreases, including the nonmonotone four-dimensional Mehler result. Its purpose is to expose coefficient and curvature mistakes, not to estimate a stability modulus.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_diagnostics.pdf}
\caption{Finite diagnostic residuals, not noise bounds. Top: maximum tensor error for Mehler kernels in $n=2,4$ and the isotropic tensor error on the unit $S^4$. The horizontal axis runs toward smaller maximum radius. Bottom: point positions on a logarithmic scale show the last $S^4$ error with and without the required curvature term; the values are also labeled. The fitting condition numbers are approximately $1.62\times10^6$, $6.87\times10^6$, and $1.96\times10^5$, respectively. No measurement noise is added.}\label{fig:diagnostics}
\end{figure}
The last Mehler tensor errors are $5.32\times10^{-11}$ and $2.58\times10^{-11}$. The last $S^4$ error is $9.56\times10^{-12}$; increasing the spectral cutoff from 6,500 to 7,500 and tightening quadrature changes the recovered tensor by at most $2.29\times10^{-14}$ across the tested radii. Omitting the curvature correction instead produces an error near $1.90\times10^{-2}$. The Mehler models are noncompact diagnostics, outside the global theorem's hypotheses; the sphere has homogeneous geometry and constant potential. These tests do not implement complete response-to-force recovery on a generic curved nonconstant-potential system, nor do they give rigorous numerical error enclosures.

A new closed-torus diagnostic evaluates \eqref{eq:torusresponse} at $\beta=1$ in dimension two, with integer base frequencies from $4$ to $128$. It includes the resonant terms and compares thermal mode cutoffs $24$ and $32$ using 75-digit arithmetic; the displayed values agree at that working precision. This is a high-precision diagnostic, not an interval enclosure. The target is $B_{11}\approx-0.0126393$, and the analytic envelope \eqref{eq:torusM}, evaluated by finite sums, is $M_1\approx71.1003$. Figure~\ref{fig:band} adds deterministic response noise of magnitude $10^{-10}$ with worst-case signs selected separately for each estimator evaluation. The observed errors eventually increase with frequency, as the theorem predicts. A further 250 high-precision comparisons check the corrected paired sum, with a negative control rejecting omission of the even-mode correction. Eight hundred exact rational checks separately test the estimator identities and bounds on finitely many inputs; the general algebraic inequalities have Lean proofs.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure3_band.pdf}
\caption{Closed flat-torus diagnostics and conservative analytic envelopes for $B_{11}$. The noise magnitude is $10^{-10}$ in deconvolved response values, with worst-case signs selected separately for each evaluation rather than one common noise realization across overlapping pairs. Panel A uses one mode $k$ and exact density; panel B uses modes $k$ and $2k$. Thus equal base frequencies do not mean equal maximum acquisition frequency. The envelope is derived analytically; the plotted torus values are finite-sum numerical evaluations.}\label{fig:band}
\end{figure}

\subsection{Scope of formal verification}\label{sec:formal}
The curved endpoint estimate, Fourier endpoint integral, heat-time continuation, projector recovery, and global inverse theorem are established by the analytic argument above. The accompanying Lean checks cover the finite components described here; they do not certify the complete inverse theorem.

The inherited packet contains thirteen modules covering finite tensor and polynomial mathematics, an actual three-dimensional Gaussian endpoint interface, force identities, and gauge statements. Their historical evidence is preserved. This release freshly rebuilds five selected inherited modules, containing 37 theorem or lemma declarations: the directional and second-jet tensor modules, scalar-midpoint cancellation, low-degree Gaussian Hermite identities, and the Laplace primitive. The remaining historical modules were not freshly compiled. The earlier directional module contains a different position-space expression with a dimension-four exclusion; the present results instead use the dimension-independent scalar-midpoint expression of \eqref{eq:q4}.

Three new substantive modules contain 28 named theorem or lemma declarations. They prove the single-sample and two-scale estimator inequalities, division by a known nonzero gain, density and curvature-correction error propagation, finite-frame polarization and the sharp Frobenius factor in \eqref{eq:tensorbound}, and an algebraic certificate for the balanced frequency. Direct joins connect the estimators to the inherited finite scalar-midpoint coefficient. A torus module proves the nonresonant rational summand identity and its low-mode bound. It does not prove the infinite thermal sum, resonance bookkeeping, or the full constant in \eqref{eq:torusM}. Eight separate numeric witnesses and nine deliberately false mathematical controls test nonvacuity and coefficient sensitivity.

Fresh object-import checks audit the declarations and their standard axioms, with no accepted \texttt{sorry} or custom axiom. The accepted dependencies are \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The compiler is Lean 4.35.0 with mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. Declaration counts describe inventory, not the fraction of the global theorem verified.

The formal statements assume the scalar response remainder and observation-error model. They do not establish Proposition~\ref{prop:bandexpansion}, the pair-test synthesis, the Fourier transformation, the manifold realization of the coefficient, or stability of the analytic continuation chain. The inherited Gaussian and Laplace modules likewise do not prove the multidimensional all-degree Fourier/Fubini join. Those boundaries are part of the verification claim.

\section{Scope and remaining questions}\label{sec:limits}
The theorem is an exact information statement for a real scalar, noninteracting, smooth, closed system, with calibrated control units and a fixed kinetic coefficient. It recovers $Q$ modulo one constant, not an absolute energy origin. Connectedness of the laboratory lets the force identity fix one common local gauge and lets projector continuation reach every laboratory point.

An additive smooth response background preserves each local singular coefficient. A smoothing measurement filter can remove those coefficients, so tolerance of the former does not imply tolerance of finite bandwidth. The recovery of all jets and analytic heat-time continuation yield no global finite-measurement or noise-stability estimate. Section~\ref{sec:finiteband} supplies only a calibrated, averaged second-jet bound under quantitative remainder and acquisition assumptions. Stability of already-given interior spectral data~\cite{Lu2025} does not supply the missing response-to-spectrum estimate.

The scalar force identity has no pair-force term. It therefore cannot be transferred unchanged to interacting systems. Magnetic fields, matrix-valued operators, boundaries, unknown control gains, and noncompact geometry require different arguments. Even a real-scalar measurement family has a complex-conjugation ambiguity in a magnetic extension. The earlier nonlinear point-trap protocols and conditional finite-scale stencils belong to separate observation models and are not premises of this theorem.

The theorem identifies a thermal observation class that determines the marked global system through a constrained all-jet argument and established wave inverse theory. A quantitative global version would require control of high-order singular-coefficient extraction and the subsequent continuation in heat time. The bounded-frequency second-jet theorem does not supply these estimates. Its local remainder constant is not estimated from the observed data; the explicit torus constant belongs to a separate globally observed model. The literature comparison remains scoped: the full text of Hunt and several older response papers was not available, so no comprehensive priority claim is made.

\section*{Author contribution and use of AI}
Mark Gladden directed the research program and the selection and development of this manuscript. OpenAI AI systems made substantive contributions to mathematical exploration, proof development and criticism, literature comparison, code and Lean development, drafting, and editorial revision. The author is responsible for the manuscript's claims and final review. AI-assisted criticism is not external peer review, and the limited formal verification is reported separately in Section~\ref{sec:formal}. No claim of independent human validation is made.

\section*{Data and code availability}
The accompanying research packet preserves the analytic source, exact-check programs, numerical inputs and outputs, scoped Lean source and compiler receipts, and a versioned literature index. The three diagnostic programs can be rerun without altering the retained source. Bibliographic links identify the pinned primary versions, and the literature index records the exact sections inspected and source-access limits. Third-party full texts are research references, not redistributed as part of the manuscript. No public archive deposition or public release is asserted here.

\appendix
\section{Finite remainder bookkeeping}\label{app:ledger}
The proof uses arbitrarily many finite estimates, not an infinite-order calculation at one truncation. For a remainder $t^N R_N$ whose $(X,v)$ derivatives through order $L$ are uniformly bounded, the worst pointwise bound after $L$ spatial derivatives of $G_tR_N$ is
\[
C t^{N-n/2-L/2}.
\]
Condition~\eqref{eq:CL} makes this integrable at zero and gives a $C^L$ endpoint remainder by dominated differentiation and continuity. Derivatives in $X$ of the tangent metric inside the Gaussian add polynomial factors in $v/\sqrt t$, which are absorbed by a slightly wider Gaussian. This does not worsen the power of $t$.

A long-factor time Taylor expansion through order $N-1$, differentiated spatially through order $L$, is controlled by positive-time kernel derivatives through order $2N+L$, or by the corresponding bounded time derivatives. All those are available by \eqref{eq:spectralbounds}. The short-factor quotient estimate \eqref{eq:strong} supplies the same finite derivatives directly. It is stronger than an absolute heat-kernel remainder: dividing an absolute $O(t^N)$ error by $G_t(v)$ at fixed $v\ne0$ is not legitimate.

For symbol extraction at an even jet degree $d$, Proposition~\ref{prop:curved} uses $K=d/2+1$. After $\xi$ derivatives of total order $b$, the two applications of Lemma~\ref{lem:estimate} have distinct budgets:
\begin{itemize}
\item The time remainder is $t^K$ times a bounded amplitude, so $r_0=0$. Take $N_v>d+4+b$ to obtain symbol order at most $-d-4$.
\item At time coefficient $j\le d/2$, the spatial remainder vanishes to order $r_0=d-2j+1$. Take $N_v>d+3+b$ to obtain symbol order at most $-d-3$.
\end{itemize}
These inequalities are strict: equality at the integration exponent $-1$ can introduce a logarithm. The larger budget suffices for both remainders. Additional midpoint derivatives require the corresponding finite amplitude and metric derivative bounds; as in Lemma~\ref{lem:estimate}, polynomial-weighted Gaussians preserve the powers of $t$. The bounds hold uniformly on each fixed compact patch. This isolates the order $-d-2$ coefficient with a remainder of order at most $-d-3$. Increasing the desired symbol order repeats this finite procedure.

A bounded remainder amplitude alone is insufficient. For example, $\cos(s/t^2)$ is bounded but has unbounded $s$ derivatives as $t\downarrow0$; multiplying it by a Gaussian and integrating can fail to produce a differentiable result. Nor does a valid fixed $C^1$ remainder suffice for every later jet: a degree-four endpoint correction in three dimensions can produce a $|v|^3$ term, which is $C^1$ but is not smooth. These are failures of weakened hypotheses, not counterexamples under \eqref{eq:strong}.

\section{Even-dimensional logarithms}\label{app:logs}
The Fourier proof does not delete logarithmic terms. To see the issue directly, write $n=2m$ and take a Fischer component $P(v)=|v|^{2a}Y_l(v)$, where $Y_l$ is harmonic and homogeneous of degree $l$. Put $N_{a,l}=(a+l+1)_a$, with $(b)_0=1$. Direct Gaussian integration, modulo smooth terms near zero, gives
\begin{equation}\label{eq:logs}
\begin{gathered}
\cE(P)=|v|^{2a+2-2m}Y_l(v)c_{a,l}(v),\\
c_{a,l}(v)=\begin{cases}
\displaystyle\frac{(-1)^a(m-a-2)!N_{a,l}}{2\pi^m},&a\le m-2,\\[4pt]
\displaystyle\frac{(-1)^mN_{a,l}\log|v|}{\pi^m(a-m+1)!},&a\ge m-1.
\end{cases}
\end{gathered}
\end{equation}
One derivation expands the finite polynomial $e^{-t\Delta}(|v|^{2a}Y_l)$ using
\[
\Delta(|v|^{2a}Y_l)=2a(2a+2l+n-2)|v|^{2a-2}Y_l
\]
and integrates each Gaussian time power after substituting $u=|v|^2/(4t)$. The noncritical powers give the first branch. At and beyond the integer poles the incomplete-gamma expansion gives the displayed logarithmic coefficient; the smooth polynomial pieces depend on the cutoff and are discarded only as smooth terms. Combining the finite coefficients yields $N_{a,l}$. This is also checked against the unique Fourier transform in Lemma~\ref{lem:polynomial}.

At fixed total degree $d=2a+l$, every coefficient in \eqref{eq:logs} is nonzero. In the first branch the angular harmonic degree exceeds the radial homogeneous degree, so the term is not a smooth polynomial. In the second branch a nonzero polynomial multiplies $\log|v|$. Harmonic angular independence prevents cancellation between distinct $l$. If all logarithms are incorrectly discarded, the apparent degree-$d$ kernel becomes
\begin{equation}\label{eq:falsekernel}
|v|^{2m-2}\mathcal P_{d-2m+2},
\end{equation}
where $\mathcal P_k$ denotes homogeneous polynomials of degree $k$ and is zero for $k<0$. Thus in dimension two every jet disappears under that deletion, while in dimension four all multiples of $|v|^2$ disappear. For example, $\cE(1)=-\pi^{-1}\log|v|$ in dimension two, and $\cE(|v|^2)=2\pi^{-2}\log|v|$ in dimension four, modulo smooth terms. The nonzero Fourier coefficient \eqref{eq:firstnew} includes this information automatically.

\section{Proof and verification map}\label{app:map}
The following distinction separates analytic proof from machine-checked substatements.
\begin{enumerate}
\item Duhamel differentiation and the principal symbol give \eqref{eq:metric}. This observation-to-geometry identification is analytic.
\item Strong short-time quotient estimates give the actual amplitude \eqref{eq:actualamplitude}; \eqref{eq:ab} and \eqref{eq:q4} identify its second jet. Finite cancellation and tensor injectivity have new Lean checks, but the heat-kernel/Fourier realization does not.
\item Orbital convergence, the Ricci commutator, and \eqref{eq:force} calibrate the potential. Inherited Lean finite-orbital and convergent-truncation interfaces do not themselves establish the manifold spectral realization.
\item Lemmas~\ref{lem:polynomial} and~\ref{lem:estimate}, with Proposition~\ref{prop:curved}, give all jets. Low-degree Gaussian derivative and Laplace primitive checks are proper subsets, not a formal verification of these lemmas.
\item Heat-time holomorphy, exponential-series uniqueness, and strong elliptic unique continuation give the common local projectors. These steps are analytic.
\item Theorem~\ref{thm:band} and finite-frame error propagation have scoped Lean inequalities under the stated scalar model. Proposition~\ref{prop:bandexpansion}, acquisition synthesis, and the full torus envelope remain analytic.
\item Equation~\eqref{eq:wavebound} supplies the common complete wave map; the marked conclusion is the cited Saksala--Shedlock theorem. Neither step is formalized in the supplied packet.
\end{enumerate}
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}